\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,microtype,indentfirst,needspace}
\usepackage[paper=a4paper,textwidth=15cm,textheight=23.5cm,centering]{geometry}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,linktoc=all]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\eps}{\varepsilon}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\one}{\mathbf 1}
\newcommand{\gam}{\gamma}
\newcommand{\kk}{\kappa}
\hypersetup{pdftitle={Square-root cancellation for exponential sums along (t, t squared, phi(t), psi(t))}}
\title{Square-root cancellation for exponential sums\\[2pt]along $\boldsymbol{(t,t^2,\phi(t),\psi(t))}$}
\makeatletter
\renewcommand{\@maketitle}{%
\begin{center}
\begin{minipage}{14cm}\centering
{\Large\bfseries\@title\par}
\end{minipage}\par
\medskip
{\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
\end{center}}
\makeatother
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\hypersetup{pdfauthor={Ziming Wang}}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{2020 \textit{Mathematics Subject Classification}. Primary 11L07.
Secondary 42B10. \par
\textit{Key words and phrases.}
Exponential sums, square-root cancellation, decoupling, oscillatory integrals.}
\endgroup
\begin{abstract}
We prove Demeter's square-root cancellation conjecture
\cite[Conjecture~8.1]{Dem} for exponential sums along $(t,t^2,\phi(t),\psi(t))$.
For $11\le p\le12$ we obtain the mean $L^p$ bound $O_{\eps,\phi,\psi}(N^{1/2+\eps})$
over the first two periods and the symmetric intervals of radii $N^a,N^b$,
where $a\ge b\ge0$ and $a+b=p/2-3$. We require only $C^4$ phases for which
$\phi'''$ and $(\psi'''/\phi''')'$ are bounded away from zero. When $a\ge2$ or $p=12$,
the coefficients may be arbitrary complex numbers of modulus at most one.
For $a<2$ a decomposition according to curvature permits the third derivative
of the phase to vanish inside the summation interval.
\end{abstract}
\begingroup
\small
\setlength{\baselineskip}{11.6pt}
\tableofcontents
\endgroup

\section{Introduction}

\subsection{Background and motivation}

Let $e(t)=\exp(2\pi\mathrm i t)$. For an integer $N\ge2$, an interval
$I\subset[N/2,N]$ and a curve $\gam(t)=(t,t^2,\phi(t),\psi(t))$ on $[1/2,1]$,
consider the sum
$$
 S_I(X)=\sum_{n\in I\cap\Z}e(X\cdot\gam(n/N)).
$$
The first two variables have periods $N$ and $N^2$. For the full interval $I$,
orthogonality in $X_1$ gives a mean square of order $N$, independently of
$X_2,X_3,X_4$. Near the origin, on the other hand, the summands have nearly the
same argument. If $\phi'$ and $\psi'$ are bounded, this gives $|S_I|\gtrsim N$
on a box of fixed positive volume. On the box with last two side lengths
$N^a,N^b$, the resulting lower bounds $N^p$ and $N^{3+a+b+p/2}$
for the $p$th moment agree in order precisely when
$$
 3+a+b=p/2.
$$
At this volume Demeter \cite[Conjecture~8.1]{Dem} asked whether the moment
is $O_\eps(N^{p+\eps})$ for $11\le p\le12$, $a\ge b\ge0$ and
$(X_3,X_4)\in[0,N^a]\times[0,N^b]$. Our references to \cite{Dem} use
the numbering in the preprint, where the question appears on p.~26. The conjecture is
stated there for the full sum and for analytic phases on $(0,3)$ with
bounded first through fourth derivatives on $[1/2,1]$, $|\phi'''|\gtrsim1$,
and the two-parameter condition
$$
 \left|\phi'''(t)\psi^{(4)}(s)-\phi^{(4)}(t)\psi'''(s)\right|\gtrsim1
 \quad (1/2\le t,s\le1).
$$
This determinant condition is used for transversality in \cite{Dem}.
Our proof uses its restriction to the diagonal.

Bourgain \cite{Bou} obtained the case $(p,a,b)=(12,2,1)$ in his work on the
Riemann zeta function. Demeter \cite[Theorem~1.2]{Dem} established the
twelfth moment bound for $3/2\le a\le2$. At $b=0$ the whole range
$11\le p\le12$ follows from the three-dimensional theorem of Demeter,
Guth and Wang \cite{DGW} (Theorem~3.3 and Remark~3.4 in the preprint).
Freeze $X_4$
and absorb its phase into the coefficients. Extend $\phi$ to $[0,1/2]$ by
its cubic Taylor polynomial at $1/2$, preserving the lower bound for
$|\phi'''|$. In their coordinates $x_j=X_j/N^j$, $1\le j\le3$, take
$\beta=3-a$. Then $p=12-2\beta$, and the Jacobian $N^6$ converts the bound
$N^{6-2\beta+\eps}$ to $N^{p+\eps}$. Coefficients in the closed unit disk,
including zeros, are allowed by convexity.

For the moment curve $(t,t^2,t^3,t^4)$, Glidewell \cite[Corollary~1.4]{Gli}
proved a bound with arbitrary coefficients of modulus at most one for
$2\le a\le3$, $0<b\le1$ and $11\le p\le14$ on the same critical line.
Fang, Fang, Guo and He \cite[Theorem~1.1]{FFGH} proved the full positive-box
estimate for this curve and every interval $I$. Their results also include
positive-box estimates below $p=11$. On symmetric boxes Demeter's example
\cite[Theorem~8.2]{Dem} rules out the corresponding estimate when $p<11$
and $b>0$. The distinction matters already for the moment curve, since
$6X_3+24tX_4$ can vanish when the signs differ. For a general pair of
phases this can happen even on the positive box, as for $(t^3,-t^4)$.

\subsection{Main results}

Let $\phi,\psi$ be real-valued, let $C\ge1$ and assume on $[1/2,1]$ that
\begin{equation}\label{eq:class}
\begin{aligned}
 &\phi,\psi\in C^4,\quad
 \max_{1\le j\le4}\left(\|\phi^{(j)}\|_\infty+\|\psi^{(j)}\|_\infty\right)\le C,\\
 &|\phi'''|\ge C^{-1},\quad
 \rho=\psi'''/\phi''',\quad |\rho'|\ge C^{-1}.
\end{aligned}
\end{equation}
The lower bounds are pointwise. The determinant on the diagonal is
$(\phi''')^2\rho'$. To see that the off-diagonal requirement can fail,
choose $\phi'''(t)=\exp(2t^2)$ and $\psi'''(t)=t\exp(2t^2)$. Then
$\rho'=1$, but the two-parameter determinant is
$\exp(2(t^2+s^2))(1+4s(s-t))$, which vanishes at $(t,s)=(1,1/2)$.
\begin{theorem}\label{th:main}
Suppose \eqref{eq:class} holds and
$$
 11\le p\le12,\quad a\ge b\ge0,\quad a+b=\kk=p/2-3 .
$$
For every $\eps>0$, every integer $N\ge2$ and every interval
$I\subset[N/2,N]$ one has
\begin{equation}\label{eq:goal}
 \int_{[0,N]\times[0,N^2]\times[-N^a,N^a]\times[-N^b,N^b]}
 |S_I(X)|^p\,dX\lesssim_{C,\eps} N^{p+\eps}.
\end{equation}
If $a\ge2$ or $p=12$, the same estimate holds with coefficients $c_n\in\C$,
$|c_n|\le1$, inserted in the sum, and with arbitrary translates of
the last two intervals.
\end{theorem}

The volume is $4N^{p/2}$, so the mean $L^p$ norm is $O_{C,\eps}(N^{1/2+\eps})$.
Restricting to the positive box and setting $X_1=Nx_1$, $X_2=N^2x_2$
gives $N^{p-3+\eps}$ in Demeter's coordinates. Thus the theorem answers
both Conjecture~8.1 and its twelfth moment case, Conjecture~1.1 of \cite{Dem}.
The ranges of the unweighted conjecture beyond the results for general phases
quoted above are $11\le p<12$ with $b>0$, and $p=12$ with $2<a<3$.

We explain why the diagonal condition alone makes no additional demand on a
uniform unweighted estimate for the full analytic class. The reduction also
applies to the known twelfth moment range of \cite{Dem}. First, independent
sign changes of the two phases give all four quadrants. Second, projection onto
an interval of integers in the first variable costs $O(\log(2N))$ in norm,
by the geometric sum formula for the Dirichlet kernel. Finally, a uniform
bound for analytic phases extends to $C^4$ phases satisfying the same
two-parameter bounds, with slightly relaxed constants. Approximate their
fourth derivatives uniformly by polynomials and integrate four times with
matching initial data. For fixed $N$ one can then pass to the limit uniformly
on the box.

To obtain the two-parameter bounds locally, choose $h$ in a short parameter
interval $H$ and set $\widetilde\psi=\psi-\rho(h)\phi$. Denote the
two-parameter determinant for this pair by $D_h(t,s)$. For $s,t\in H$,
$$
\begin{aligned}
 D_h(t,s)&=\phi'''(t)\phi'''(s)\rho'(s)\\
 &\quad+(\rho(s)-\rho(h))
 \left(\phi'''(t)\phi^{(4)}(s)-\phi^{(4)}(t)\phi'''(s)\right).
\end{aligned}
$$
The error is $O_C(|H|)$ and the first term has modulus at least $C^{-3}$.
For large $N$ choose an even integer $M$ comparable to $\delta N$, with
$\delta>0$ sufficiently small in terms of $C$. Cover the integer range by
$O_C(1)$ blocks $k+[M/2,M]$ contained in $[N/2,N]$, cutting overlaps by
interval projection. Take $H=(k+[M/2,M])/N$ on each block and compose
$\phi,\widetilde\psi$ with $s\mapsto(k+Ms)/N$. The determinant acquires
the factor $(M/N)^7$ and remains bounded away from zero. In unit-period
coordinates the shift $n=k+m$ gives the measure-preserving shear
$x_1\mapsto x_1+2kx_2$ on the torus. The last two coordinates become
$X_3+\rho(h)X_4,X_4$ and lie in symmetric intervals of radii
$C' M^a,C' M^b$ since $a\ge b$. Absorb the fixed dilation $C'$ into the
phases and apply the estimate at $M$. This proves the reduction, with the
projection logarithm absorbed in $N^\eps$. For a single fixed moment curve,
the positive-box result of \cite{FFGH} does not itself provide the independent
sign changes used here.

At $p=12$ the assertion about coefficients follows from the unweighted
estimate for the same parameters. Absorb translations of the last two axes
into the coefficients. For $H>0$ let $w_H(t)=2(1-|t|/(2H))_+$.
This function majorizes the indicator of $[-H,H]$ and has nonnegative
Fourier transform, since it is a positive multiple of the convolution
of two copies of $\one_{[-H,H]}$. Integrate the twelfth power against
$w_{N^a}(X_3)w_{N^b}(X_4)$ over the first two periods and $\R^2$ in the
last two variables. On expanding into six factors and their conjugates,
the first two integrals impose equality of the sums of indices and of
their squares. The two remaining Fourier factors are nonnegative.
The triangle inequality thus bounds the integral by its value with all
coefficients equal to one. The weights are bounded by two and supported
on the doubled intervals. Replacing $(\phi,\psi)$ by $(2\phi,2\psi)$
in the unweighted bound covers this enlargement with a fixed change in
the constants. In particular the same observation applies to the known
twelfth moment range discussed above. For $p<12$ we use a direct weighted
argument only in the range $a\ge2$.

\subsection{Organization}

Section~\ref{sec:geometry} establishes transversality and the cone estimate.
In Section~\ref{sec:broad} we adapt the pruning argument of
\cite[Sections~4--7]{Gli}. A three-factor estimate on slices complements
a four-factor estimate in the full space. Section~\ref{sec:local} turns
these bounds into a local moment estimate and proves the theorem for $a\ge2$.
For $a<2$ we follow the rational approximation and rescaling strategy of
\cite[Sections~2--4]{FFGH}. Section~\ref{sec:arcs} gives a maximal oscillatory
integral estimate. The curvature partition in Section~\ref{sec:tree} deals
with possible zeros of $X_3\phi'''+X_4\psi'''$. In Section~\ref{sec:apply}
we verify the short sum bounds after each change of scale.

\subsection{Notation}

We use the following conventions.
\begin{itemize}
\item All integrals and norms use Lebesgue measure. The Fourier kernel is
$e(-X\cdot\xi)$. We write $\one_E$ for the indicator of $E$.
\item We write $A\lesssim B$ if $A\le C'B$ with $C'$ depending only on
\eqref{eq:class} and the fixed bounds for the parameter intervals.
We write $A\sim B$ if $A\lesssim B$ and $B\lesssim A$. Additional
dependences are indicated by subscripts or stated locally.
\item Throughout the proof $\kk=p/2-3\in[5/2,3]$. Constants are uniform
in $p,a,b$ on the stated range. We may decrease auxiliary exponents in
bounds with $N^\eps$ before absorbing fixed powers of $\log(2N)$.
\end{itemize}

\section{Geometry of the curve and the projected cone}\label{sec:geometry}

\subsection{Normalizations and transversality}

In this section we allow \eqref{eq:class} on any fixed bounded interval.
Let $\mathcal R_h f$ denote $f$ minus its Taylor polynomial of degree two
at $h$. For $t=h+\sigma y$ with $0<\sigma\le1$, define
\begin{equation}\label{eq:rescale}
 \phi_I(y)=\sigma^{-3}\mathcal R_h\phi(t),\quad
 \psi_I(y)=\sigma^{-4}\mathcal R_h(\psi-\rho(h)\phi)(t),\quad
 \gam_I(y)=(y,y^2,\phi_I(y),\psi_I(y)).
\end{equation}
The index $I$ specifies $h,\sigma$. On bounded $y$ intervals the
normalized phases satisfy \eqref{eq:class} with uniform constants,
since $\phi_I'''(y)=\phi'''(t)$ and
$$
 \frac{\psi_I'''(y)}{\phi_I'''(y)}
 =\frac{\rho(t)-\rho(h)}{\sigma}.
$$
The derivative in $y$ of this ratio is $\rho'(t)$.
Since $\psi_I^{(4)}(y)=(\psi^{(4)}-\rho(h)\phi^{(4)})(t)$ and
$\phi_I^{(4)}(y)=\sigma\phi^{(4)}(t)$, the fourth derivatives are
bounded as well. The derivatives of orders one and two vanish at $y=0$
and are controlled by integration. For $P_X(t)=X_2t^2+X_3\phi(t)+X_4\psi(t)$,
the corresponding linear change of variables is
\begin{equation}\label{eq:transform}
 D_I X=\left(\sigma(X_1+P_X'(h)),\ \sigma^2P_X''(h)/2,\
 \sigma^3(X_3+\rho(h)X_4),\ \sigma^4 X_4\right).
\end{equation}
It has determinant $\sigma^{10}$, and
$X\cdot\gam(t)=X\cdot\gam(h)+D_I X\cdot\gam_I(y)$.
Subintervals will be normalized directly from the initial curve,
so no iteration of the constants in \eqref{eq:class} occurs.

The matrix with columns $v_j(t)=\gam^{(j)}(t)/j!$, $1\le j\le4$,
has determinant $(\phi''')^2\rho'/144$ and hence a uniformly bounded
inverse. Write $\gam_d$ for the first $d$ coordinates of $\gam$, $d=3,4$.
If $t_1,\ldots,t_d$ belong to fixed pairwise separated intervals, the
absolute Jacobian of
$$
 \Phi_d(t_1,\ldots,t_d)=\sum_{i=1}^d\gam_d(t_i)
$$
is bounded below. In dimension four, a singular tuple would give a
nontrivial linear combination of $1,t,\phi',\psi'$ with four distinct
zeros. By Rolle's theorem twice, $\phi'''(u+v\rho)$ would have at least
two zeros, where $u,v$ are the last two coefficients. The monotonicity
of $\rho$ forces $u=v=0$, and a linear polynomial with four zeros vanishes
identically. In dimension three use the three functions $1,t,\phi'$ and
the nonvanishing of $\phi'''$.

For uniformity, subtract the constant terms of the phases and argue by
compactness in $C^3$. The fourth derivative bounds give equicontinuity
through order three. Every limiting ratio still satisfies
$|\rho(t)-\rho(s)|\ge C^{-1}|t-s|$, so the same zero count applies.
On sufficiently small product boxes the differential of $\Phi_d$ differs
from its value at the center by less than half the least singular value
there. Integration along line segments makes $\Phi_d$ bi-Lipschitz on
each such box, and a bounded number of boxes suffice. In particular,
on a grid of mesh $R^{-1}$ only $O(1)$ tuples can map into any ball of
radius $O(R^{-1})$, with constants depending on the separation and the
radius factor.

\subsection{Two forms of sixth moment decoupling}

We record the precise versions of the Bourgain--Demeter inequalities
used below. With $n=2$ in \cite[Theorem~1.1]{BD} and $n=3$ in
\cite[Theorem~1.2]{BD}, the critical exponent is six in both cases.
At normal thickness $s^2$, $0<s\le1$, the resulting inequality is
\begin{equation}\label{eq:dec}
 \left\|\sum_I g_I\right\|_6
 \lesssim_\eta s^{-\eta}
       \left(\sum_I\|g_I\|_6^2\right)^{1/2},\quad \eta>0 .
\end{equation}
Here $g_I$ are Schwartz functions with Fourier support in the specified
caps. The intervals $I$ have length $s$ and are drawn from a fixed grid
in a bounded parameter range. For the parabola in $\R^2$ we require
$\dist(\xi_1,I)\lesssim s$ and $|\xi_2-\xi_1^2|\lesssim s^2$.
For the cone in $\R^3$ use
$$
 \{(\xi_1,\xi_2,\xi_3)=u(1,t,F(t)):1\le u\le2\},
 \quad \|F\|_{C^3}\lesssim1,\quad |F''|\gtrsim1 .
$$
Here $\xi_1$ stays in $[1,2]$, $\dist(\xi_2/\xi_1,I)\lesssim s$ and
$|\xi_3/\xi_1-F(\xi_2/\xi_1)|\lesssim s^2$ on the caps. Constants may
depend on the fixed enlargement factors.

For completeness, when $F(t)=t^2$, the map
$(x,y,z)\mapsto(x-z,2y,x+z)$ takes the cone to a circular cone.
The angle is $2\arctan t$ and the radius is $u(1+t^2)$.
A bounded number of radial subdivisions and dilations place this
in the standard truncation. The projections defining this subdivision
can be smooth functions of $x+z$ with uniformly integrable kernels
in that variable. After taking a sufficiently large fixed multiple of
the canonical scale, two angular grids shifted by half a cell ensure
that each cap lies in one of the resulting sectors. Coloring by a
bounded number of classes separates distinct caps assigned to one
sector. Thus the sharp sector projections of a sum in each class
recover the individual terms. For the parabola first place the
parameter range inside the truncation by a fixed affine normalization.
With cap length $As$, $A$ a large fixed constant, all projection
boundaries in the overlapping cover lie on a grid of spacing $As/2$.
Use this grid and its translate by $As/4$, induced by a shear and
translation preserving the parabola. Assign each input to a grid
whose boundaries it avoids and color to separate inputs in a cap.
Each projection in one color then returns a whole input or zero and
each input is counted a bounded number of times.

For general $F$, start with a fixed sufficiently small dyadic length $h_0$.
Take $s$ dyadic by adjusting it by a factor at most two. Assign the inputs
to grid cells by their centers, using a bounded number of colors if needed.
For $s\ge h_0$ the triangle inequality suffices. On a parent of length
$h\ge s$, approximate $F$ by its quadratic Taylor polynomial at the center.
The error on all caps assigned to this parent, including the original
thickness, is $O(h^3+s^2)$. Choose the next dyadic length $h'$ by rounding
$\max(h^{3/2},s)$ up to a power of two. Subtract the affine Taylor terms
by a linear transformation in frequency, center the slope and divide it by
$h$, and divide the last coordinate by $h^2F''(t_*)/2$, where $t_*$
is the parent center.
The new thickness is $O((h'/h)^2)$ and each child sum occupies a quadratic
cone cap of angular length $O(h'/h)$.

Apply the quadratic estimate to the child sums, always returning to the
original supports before the next approximation. Each linear change has
the same norm factor on both sides. There are $O(\log\log(4/s))$ steps
until the scale $s$ is reached. With exponent $\eta/2$ the product of
the losses is bounded by
$$
 C_\eta^{O(\log\log(4/s))}\prod_h(h/h')^{\eta/2}
 \lesssim_\eta s^{-\eta}.
$$
This proves \eqref{eq:dec}. When slopes cross an endpoint we may extend
$F$ a fixed small distance by its cubic Taylor polynomial there. Its
bounded third derivative preserves the curvature lower bound on this
extension.

\section{A broad estimate on boxes}\label{sec:broad}

\subsection{The model}

Assume \eqref{eq:class} on $[0,1]$. Take a dyadic integer $J\ge2$,
$T\ge J^2$ and $1\le W\le T$. For each dyadic interval $\theta$ of length $J^{-1}$
let $f_\theta$ be a Schwartz function with Fourier support in the
$C/T$ neighborhood of $\gam(\theta)$ and with
$$
 |f_\theta(X)|\le(1+|X|/T)^{-10}.
$$
Fix four pairwise separated dyadic intervals $T_1,\ldots,T_4\subset[0,1]$
and set $F_i=\sum_{\theta\subset T_i}f_\theta$. We set the unused $f_\theta$
equal to zero. Let $\mathcal B$ be a box of side lengths $T,T,T,W$ parallel to
the coordinate axes.

\begin{proposition}\label{pr:broad}
For $p=6+2\kk$, $5/2\le\kk\le3$, we have
\begin{equation}\label{eq:broad}
 \int_{\mathcal B}\min_{1\le i\le4}|F_i|^p
 \lesssim_\eps J^{p/2+\eps} T^3\max(W,J^\kk/T).
\end{equation}
The constant may also depend on the four fixed intervals.
\end{proposition}

The model for this estimate is \cite[Theorem~1.3]{Gli}. We prove the
proposition in this section. We stop when a smoothed sum of squares is
large. At that scale orthogonality controls the fraction of a cube covered
by the level set. Decoupling for the projected cone then controls the
number of these cubes.

Let $\lambda$ run over dyadic amplitudes between $\sqrt J$ and $2J$,
set $H=\lambda^2/J$ and let
$$
 X_\lambda=\{X\in\mathcal B:\min_i|F_i(X)|\ge\lambda\}.
$$
On every slice of fixed $X_4$ the sum of squared $L^2(\R^3)$ norms
of the $f_\theta$ is $O(JT^3)$. Bounded overlap in the first Fourier
coordinate gives the same bound for each $F_i$. Hence the range below
$2\sqrt J$ contributes $O(J^{p/2}T^3 W)$.

Choose a small parameter $\zeta>0$ and write $Q=J^\zeta$.
In \eqref{eq:dec} we use $\eta=\zeta$ throughout this section.
For large enough $J$ choose dyadic scales
$$
 1=R_0<R_1<\cdots<R_m=J,\quad
 Q^{1/3}\le R_{j+1}/R_j\le 2Q,\quad m=O(1/\zeta).
$$
For example, divide the integer $\log_2 J$ into nearly equal parts.
We take $R_1$ large enough that its grid refines the four intervals.
We write $X\lessapprox Y$ in this section for
$X\le C_\zeta Q^{C_*}Y$, with the permitted dependences above and
an absolute exponent $C_*$ independent of $\zeta$.
In particular, $(C_\zeta)^m$ is allowed in the constant.
We specify where powers of $Q$ are incurred. Bounded $J$ can always
be treated by the triangle inequality.

\subsection{Pruning and stopping}

For an interval $I$ of length $R^{-1}$, $R=R_j$, with center $t_I$,
use the symmetric box
$$
 B_I=\left\{\sum_{a=1}^4 b_a v_a(t_I):
       |b_a|\le d_a(R)=\max(R^{-a},T^{-1})\right\}
$$
and the dual norm $r_I(X)=\sum_a d_a(R)|X\cdot v_a(t_I)|$.
For a child $I'$ in the next grid,
$B_{I'}\subset C B_I$ and $\gam(t_{I'})-\gam(t_I)\in C B_I$.
Indeed, expand $v_a$ through $v_3$ about $t_I$ with error
$O(R^{a-4})$ for $a\le3$. When multiplied by $d_a(R_{j+1})$ this
error is $O(d_4(R))$. The fourth frame vector only requires a uniform
bound. The same inclusion gives $r_{I'}\lesssim r_I$.

Let $w_I$ be the probability density proportional to
$(1+r_I)^{-100-10(m-j)}$. Let $\chi_I$ be a nonnegative Schwartz
probability kernel adapted to the same dual box with Fourier support
in $B_I$. One obtains it by scaling the square modulus of a fixed
Schwartz function of small Fourier support.
For the finest grid let $u_\theta=h_\theta=f_\theta$. Define
\begin{equation}\label{eq:prune}
 u_I=\sum_{I'\text{ child of }I}h_{I'},\quad
 W_I=w_I*|u_I|^2,\quad
 h_I=u_I\left(\chi_I*\one_{\{W_I\le A^2\}}\right),
 \quad A=C_0 J/\lambda
\end{equation}
on the coarser grids down to $R_1$. Also define $W_\theta$ by the
same convolution. The Fourier supports of $u_I,h_I$ lie in
$\gam(t_I)+C_m B_I$ by the inclusions above. The input at scale $J$
satisfies the same assertion by Taylor expansion. The smoothed spatial
cutoff in \eqref{eq:prune} has bounded derivatives of all orders and
Fourier support in $B_I$ in the distributional sense.

All $u_I,h_I$ are Schwartz functions by induction. Choose a smooth
frequency cutoff equal to one on $\gam(t_I)+C_m B_I$, supported in a
fixed enlargement. The absolute value of its inverse Fourier transform is
$O_m(w_I)$ by scaling and rapid decay. Reproduction and Cauchy--Schwarz
give $|u_I|^2\lesssim_m W_I$. For $d=100+10(m-j)$ we have
$$
 W_I(X)\le(1+r_I(X-Y))^d W_I(Y).
$$
It follows that
\begin{equation}\label{eq:height}
 |h_I|\lesssim_m\min(J/R,A),\quad
 |u_I-h_I|\lesssim_m W_I/A .
\end{equation}
For $W_I(Y)\le A^2$ we have
$|u_I(X)|\lesssim_m A(1+r_I(X-Y))^{d/2}$, which suffices after integration
against $\chi_I(X-Y)$. For the complement use
$\one_{\{W_I>A^2\}}(Y)\le W_I(Y)^{1/2}/A$ and compare $W_I(Y)$ with
$W_I(X)$. This gives the second inequality. The bound $J/R$ follows
from $|h_I|\le|u_I|$ and the number of finest intervals. Take $C_0\ge2$,
so $A\ge1$ on the amplitude range under consideration.

Set $G_j=\sum_{|I|=1/R_j} W_I$ and $a_j=C_1^{m-j+1}$. We have
$G_m\le J$ and $G_j\lesssim_m Q G_{j+1}$. Indeed, by the child
count and Cauchy--Schwarz it suffices to prove
$w_I*|h_{I'}|^2\lesssim_m W_{I'}$. If $d'$ denotes the child exponent,
then
$$
 (w_I*|h_{I'}|^2)(X)
 \lesssim_m W_{I'}(X)\int w_I(Y)(1+r_{I'}(Y))^{d'}\,dY
 \lesssim_m W_{I'}(X).
$$
Indeed $r_{I'}\lesssim r_I$ and the parent exponent is $d'+10$ in
dimension four. No factor counting children occurs in this comparison.

For each point in $X_\lambda$ take the largest $j\ge1$ with $G_j>a_jJ$,
or $j=0$ if there is none. Let $X_j$ be the corresponding sets. Since
$C_1>1$, the finest level is excluded. For $j\ge1$ write $R=R_j$ and
$U_i=\sum_{I\subset T_i,\, |I|=1/R}u_I$. At points of $X_j$ we have
\begin{equation}\label{eq:stop}
 \min_i|U_i|\ge9\lambda/10,\quad G_j\lesssim_{m,C_1} QJ,\quad
 H\lesssim_{m,C_1} QR .
\end{equation}
The telescoping difference $F_i-U_i$ uses pruning errors at levels $l>j$
only. Thus on $X_j$,
$$
 |F_i-U_i|\lesssim_m A^{-1}\sum_{l>j}G_l
 \le (\lambda/C_0)\sum_{l>j}a_l.
$$
Choose $C_0$ sufficiently large after $C_1$ is fixed. The other estimates
follow from $G_j\lesssim_m QG_{j+1}$ and
$|U_i|^2\lesssim_m RG_j$. On $X_0$ use the sums at $R_1$. Then
$G_1\le a_1J$ and $R_1\le2Q$, so $H\lesssim_{m,C_1}Q$ on a nonempty
$X_0$. The slice $L^2$ estimate for the original sums yields
$\lambda^p |X_0|\lessapprox J^{p/2}T^3W$.

\subsection{Two local orthogonality estimates}

For $j\ge1$ let $Y$ be the union of grid cubes of side $R$ meeting
$X_j$. At fixed fourth coordinate $x_4$, let $Y'(x_4)$ be the union of
three-dimensional grid cubes of side $R$ meeting the corresponding
slice $X_j(x_4)$. These covers are chosen independently. Then
\begin{equation}\label{eq:localortho}
 H^4|X_j|\lessapprox |Y|,\quad
 H^3 |X_j(x_4)|\lessapprox |Y'(x_4)|.
\end{equation}
For the first inequality take a cube $D$ in the cover and a selected
point $X_*$ in it. Multiply $\prod_i U_i$ by a Schwartz cutoff of
Fourier width $O(1/R)$ and modulus at least one on $D$, centered at
$X_*$. Each product of four individual $u_I$, times the cutoff, has
Fourier support in an $O_m(1/R)$ ball about the sum of four curve points.
The grid count in Section~\ref{sec:geometry} bounds the overlap. Plancherel
and Cauchy--Schwarz in frequency therefore give
$$
 \int_D\prod_{i=1}^4 |U_i|^2
 \lesssim_m |D|\prod_{i=1}^4
       \sum_{\substack{I\subset T_i\\ |I|=1/R}} W_I(X_*)
 \lessapprox |D|J^4 .
$$
Here the cutoff decay absorbs the cost of comparing $W_I(X)$ with
$W_I(X_*)$, since $r_I(X-X_*)\lesssim |X-X_*|/R$. Summation and
\eqref{eq:stop} prove the first estimate. The second uses three of
the four factors and the projected curve $\gam_3$, with the same stopping
rule and the same comparisons on the slice.

\subsection{The high frequency estimate}

Expand $G_j$ using \eqref{eq:prune}. The terms in $W_I$ from children
whose grid indices differ by at most $C_2$ have total modulus, summed
over all $I$, at most $C_{m,C_2}G_{j+1}$. This follows by bounding
each product by half the sum of squares and comparing the parent and
child weights as above. Choose $C_2$ sufficiently large in terms of the
frequency support constants, then $C_1$ large in terms of $m,C_2$.
On either cover take a point $X$ and a selected point $X_*$ of its cube.
For each $l=j,j+1$, the bound $r_I(X-X_*)\lesssim1$ at level $l$ gives
$G_l(X)\sim_m G_l(X_*)$. Write $Z$ for the sum of all the terms left after
removing the close pairs. Then for some $c_m>0$,
$$
 |Z(X)|\ge c_m a_jJ-C_{m,C_2}a_{j+1}J\gtrsim_m J,
$$
where $C_1=a_j/a_{j+1}$ is chosen to dominate the comparison constants.
The choice of $C_0$ in \eqref{eq:prune} can be made last, since no support
or weight comparison depends on the pruning threshold.

Set $E=T/R$ and $M=\min(R/H,J/R)$. The estimate we need is
\begin{equation}\label{eq:high}
 \sup_{x_4}\int_{\R^3}|Z(X',x_4)|^6\,dX'
 \lessapprox
 \frac{R^4}{\min(E,R^2)}\,R(J/R)^6 M^3 T^3 .
\end{equation}
To prove it, write $\|v\|_{r,*}=\sup_{x_4}\|v(\cdot,x_4)\|_{L^r(\R^3)}$.
For the children $I'$ of the current level,
\begin{equation}\label{eq:child}
 \sum_{I'}\|h_{I'}\|_{6,*}^6\lessapprox (J/R)^2 JT^3,\quad
 \sum_{I'}\|h_{I'}\|_{12,*}^{12}
           \lessapprox R(J/R)^6 M^3 T^3.
\end{equation}
For the first inequality apply parabola decoupling at each finer step
to the sum of children in a parent of length $1/V$. Projection on
the first two coordinates puts the children in fixed enlargements
of parabola caps of length $1/V'$, where $V'$ is the next scale,
because $T\ge J^2$. Parabolic rescaling of the parent gives scale $V/V'$.
Applying \eqref{eq:dec} first to the first two variables, Minkowski to
the $\ell^2$ sum in the third variable, and then taking the supremum
in the fourth, we obtain for such a parent $P$
$$
 \|h_P\|_{6,*}^6\le\|u_P\|_{6,*}^6
 \lesssim_{m,\eta}
 (V'/V)^{2+6\eta}\sum_{P'\text{ child of }P}\|h_{P'}\|_{6,*}^6.
$$
Here $(\sum b_i^2)^3\le(\# i)^2\sum b_i^6$ for nonnegative $b_i$.
The factors telescope to at most $(J/R)^{2+6\eta}$, with a constant
$C_{m,\eta}^m$ independent of $J$. The finest terms have sixth powers
at most $O(T^3)$ by their decay. This proves the first bound since
$J^{6\eta}\le Q^6$. For the second, use \eqref{eq:height} in the form
$$
 \|h_{I'}\|_\infty^2
 \lesssim_{m,C_0}\min((J/R)^2,J/H)=(J/R)M,
$$
and multiply the first bound by $((J/R)M)^3$.

Fix the two positions of the children relative to the parent and write
$z_I=w_I*(h_{I'}\overline{h_{I''}})$ for the corresponding term of $Z$.
There are $O(Q^2)$ position pairs. Young's inequality in the mixed
norm and H\"older give
\begin{equation}\label{eq:pieces}
 \sum_I\|z_I\|_{6,*}^6\lessapprox R(J/R)^6 M^3 T^3 .
\end{equation}
Indeed $\|z_I\|_{6,*}\le\|w_I\|_1\|h_{I'}\|_{12,*}\|h_{I''}\|_{12,*}$,
and one applies Cauchy--Schwarz to the sum over $I$. Taking the supremum
before summing in \eqref{eq:child} allows the convolution kernel to vary
with $I$.

At a fixed $x_4$ project the frequency support onto the first three
coordinates and change frequency variables to
$\nu=(R\xi_1,R\xi_2/2,R\xi_3)$. Write $t=t_I$. On the support
of each term we have
\begin{equation}\label{eq:conegeom}
\begin{aligned}
 c_m/Q&\le|\nu_1|\le C_m,\quad |\nu_2-t\nu_1|\lesssim_m R^{-1},\\
 |\nu_3-\phi'(t)\nu_1-\phi''(t)(\nu_2-t\nu_1)|
      &\lesssim_m R^{-2}+E^{-1}.
\end{aligned}
\end{equation}
The lower bound uses the child separation and the first-coordinate
support width $O_m(1/R_{j+1})$. For the other bounds subtract the
child frequencies in the parent frame. The coefficient of $v_2$
has size $O_m(R^{-2})$ and the remaining error after $v_2$
is $O_m(R^{-3}+T^{-1})$ before the change of variables.
Convolution does not enlarge frequency support.

Let $s=\max(R^{-1},E^{-1/2})$. Split into signs and dyadic ranges
of $\nu_1$ by smooth multipliers with uniform $L^1$ kernel norms.
A bounded subdivision of each range and a common scalar dilation
allow us to work at $1\le\nu_1\le2$. The slope $u=\nu_2/\nu_1$
satisfies $|u-t|\lesssim_m Q/R$ by \eqref{eq:conegeom}.
When $C'_m Qs$ is small, with $C'_m$ a sufficiently large constant,
all slopes lie in the domain of $\phi'$ or its fixed extension. Then
\eqref{eq:conegeom} and Taylor's formula give
$$
 |\nu_3/\nu_1-\phi'(u)|\lesssim_m Qs^2+|u-t|^2\lesssim_m Q^2s^2.
$$
Group the parameters in intervals of length $S\sim C'_m Qs$ and apply
\eqref{eq:dec} with $F=\phi'$.
Here $F$ has a bounded $C^3$ norm and $|F''|\gtrsim1$. There are
$O(S^{-1})$ groups, so the cost after conversion to sixth powers is
$O_{m,\eta}(S^{-2-6\eta})$. If $C'_m Qs$ is bounded below, take a single
group with $S=1$ and omit this decoupling. Both cases give
$R^{-1}\lesssim S\lesssim_m Qs$.

Within a group there are $O(RS)$ terms. Their slope strips
$|\nu_2-t\nu_1|\lesssim_m Q/R$ at normalized radius have overlap
$O_m(Q)$. Smooth cutoffs in $\nu_1$ and $\nu_2-t\nu_1$, equal
to one on the respective supports, have bounded convolution norms.
The summation operator with these cutoffs has norm $O_m(Q^{1/2})$
from $\ell^2(L^2)$ to $L^2$ and $O_m(RS)$ from
$\ell^\infty(L^\infty)$ to $L^\infty$. Interpolation with weights $1/3$
and $2/3$ gives a factor $O_m(Q(RS)^4)$ in the sixth power. The full
cost on a radial range is therefore at most
$$
 C_{m,\eta} S^{-2-6\eta} Q(RS)^4
 \lesssim_{m,\eta}Q^9 R^4s^2,
$$
since $S^{-6\eta}\lesssim J^{6\eta}\le Q^6$. Jacobians cancel from both
sides of the estimates. For the terms with only polynomial decay, first
multiply by a band-limited Schwartz cutoff $\chi(X'/L)$ with $\chi(0)=1$.
For all sufficiently large $L$ its frequency width preserves the fixed
support margins. Dominated convergence in $L^6$ on each slice justifies
the limit, since the uncut terms belong to $L^6$ by Young's inequality.
Now sum over $O(Q^2)$ position pairs and $O_m(1+\log Q)$ radial ranges.
The triangle inequality costs at most $O_m(Q^{18})$ in sixth powers.
Together with \eqref{eq:pieces} this proves \eqref{eq:high}, as
$s^2=1/\min(E,R^2)$.

\subsection{Summing the stopping sets}

On $Y$ and on each $Y'(x_4)$ the lower bound $|Z|\gtrsim_m J$ allows
us to majorize the indicator by a constant times $J^{-6}|Z|^6$.
The fourth coordinates of $Y$ lie in an interval of length $O(W+R)$.
For the slice estimate integrate only over the original interval of
length $W$. Using \eqref{eq:high} in \eqref{eq:localortho}, we obtain
\begin{equation}\label{eq:X}
 |X_j|\lessapprox T^3
 \frac{M^3}{R\min(E,R^2)}
 \min\{(W+R)H^{-4},WH^{-3}\}.
\end{equation}
If $T\ge R^3$, the second alternative and $M\le R/H$ give
$|X_j|\lessapprox T^3 W H^{-6}$.
If $T<R^3$, use the first alternative. Since $2\kk-5\ge0$,
$$
 H^{\kk-1}M^3
 \le R^{\kk-1}M^{4-\kk}
 \le R^{2\kk-5}J^{4-\kk}
 \le J^{\kk-1}\le T.
$$
Multiplying by $R\le J$ also gives $R H^{\kk-1} M^3\le J^\kk$.
In the second case $R\min(E,R^2)=T$, and in the first $H\ge1$ and
$p/2\le6$. Thus in either case
$$
 H^{p/2}|X_j|\lessapprox T^3\max(W,J^\kk/T).
$$
Summing over the stopping levels and the dyadic amplitudes proves
Proposition~\ref{pr:broad}. In the convention $\lessapprox$,
the powers of $Q$ from child counts, transversality, radial subdivision
and interpolation were used a bounded number of times. The recursive
parabola estimate used only the telescoping power and a constant
depending on $m,\eta$. Taking $\eta,\zeta$ small absorbs these losses
and the amplitude logarithm.

\section{A local estimate with short sums}\label{sec:local}

\subsection{The neighborhood hypothesis}

Assume \eqref{eq:class} on $[0,1]$. Fix $N\ge2$, $C_2'>0$ and let
$$
 F(X)=\sum_\nu c_\nu e(X\cdot\gam(t_\nu)),\quad
 t_\nu\in[0,1],\quad \sum_\nu|c_\nu|\le N^{C_2'} .
$$
We allow finite or absolutely summable series and denote their restrictions
to parameter intervals by $F_I$. Use half-open partitions with the final
endpoint assigned to the last interval. Here $N$ bounds the size of the
problem and need not equal the number of terms. Constants may depend on $C_2'$.
Let $J\ge1$ be a dyadic integer, $J^2\le T\le N^{C_2'}$ and $0<W\le T$.
Let $\mathcal U$ be a measurable subset of a box of side lengths
$T,T,T,W$. Set
$$
 T_0=\min(T,J^\kk),\quad W_0=\min(T_0,\max(1,W,J^\kk/T_0)).
$$
If $J>1$ write $T_0=J^r$, so $2\le r\le\kk\le3$.
For $J=1$ take $r=2$.

For each dyadic $I$ of length $\sigma$ with left endpoint $h$ in this
partition of $[0,1]$, provided that $J_I=J\sigma\ge1$,
let $T_I=T_0\sigma^r=J_I^r$. Set
$$
 F^I(Z)=\sum_{t_\nu\in I} c_\nu
        e\left(Z\cdot\gam_I((t_\nu-h)/\sigma)\right).
$$
Here $\gam_I$ and $D_I$ are as in \eqref{eq:rescale}--\eqref{eq:transform}.
The modulus of $F^I(D_I X)$ equals $|F_I(X)|$.

\begin{proposition}\label{pr:local}
Assume that for a fixed $c_0>0$, every $I$ as above and every
$X\in\mathcal U$, the sum $F^I$ restricted to any parameter interval
of length at most $1/J_I$ satisfies
\begin{equation}\label{eq:hyp}
 |F^I_{\rm sub}(Z)|\le\Lambda
 \quad\text{whenever}\quad |Z-D_I X|_\infty\le c_0 T_I,
 \quad \Lambda\ge N^{-C_2'}.
\end{equation}
Then
\begin{equation}\label{eq:local}
 \int_{\mathcal U}|F|^p
 \lesssim_{\eps,c_0}N^\eps \Lambda^p J^{p/2}T^3\max(1,W,J^\kk/T).
\end{equation}
\end{proposition}

For the moment curve, \cite[Lemma~4.1, (4.3)]{FFGH} gives this form of
the local bound under a short sum hypothesis on an enlarged box. In our
argument we impose \eqref{eq:hyp} at every scale. In fact a change of size
$T_I$ in the fourth coordinate pulls back to a change of size
$T_0\sigma^{r-4}$ in $X_4$. This need not lie in a fixed enlargement
of the original box. We verify \eqref{eq:hyp} on the rescaled phases
themselves in Section~\ref{sec:apply}.

\subsection{Proof of Proposition~\ref{pr:local}}

Consider first the minimum of four subsums on fixed separated dyadic intervals.
We prove \eqref{eq:local} with the integrand replaced by the $p$th power
of this minimum, assuming only that the ordinary subsums
of parameter length at most $1/J$ are bounded by $\Lambda$ throughout the
$c_0T$ neighborhood of $\mathcal U$. Fix a small $\xi>0$. If $J\le N^{2\xi}$,
then $J^p\le N^{p\xi}J^{p/2}$, and summation of the short bounds suffices.
Otherwise cover the box by $O_{c_0}(N^{4\xi})$ boxes of side
$\ell=c T N^{-\xi}$ in the first three coordinates and
$\min(W,\ell)$ in the fourth. Keep only boxes meeting $\mathcal U$
and choose a measured point in each. Use a Schwartz cutoff centered
there at scale $\ell$ with Fourier width $O(1/\ell)$, majorizing one
in modulus on the box. Translate the chosen point to the origin.
This preserves Fourier supports and puts the cutoff decay in the
coordinates of Proposition~\ref{pr:broad}.
Group the parameters at dyadic scale $1/J_*$,
where $J_*\sim c' J N^{-\xi}$ and $c'$ is small enough that $J_*^2\le\ell$.
For large $N$ this grid refines the four fixed intervals. Bounded $N$
is covered by the triangle inequality. On the neighborhood each new
subsum is $O(N^\xi\Lambda)$ by subdivision. Outside it the distance to
the chosen center in units of $\ell$ is $\gtrsim_{c_0}N^\xi$. We may
therefore absorb $N^{C_2'}/\Lambda\le N^{2C_2'}$ using sufficiently
many powers of Schwartz decay, leaving the prescribed decay of order ten.

The product of each subsum with the translated cutoff, divided by
$C_\xi N^\xi\Lambda$, now satisfies the hypotheses of
Proposition~\ref{pr:broad} with $T$ replaced by $\ell$. Its frequency
support follows by multiplying a series of exponentials by the cutoff.
For the fourth width take $\max(1,\min(W,\ell))$. Since
$J_*^\kk/\ell\lesssim J^\kk/T$, summing over boxes costs at most
$C_\xi N^{(4+p)\xi}$ times the right side of \eqref{eq:local}, with
the loss $N^\eps$ there replaced by $J_*^{\eta}$. Taking $\eta,\xi$
sufficiently small proves the assertion, since $J\le N^{C_2'/2}$.
The same argument applies to the normalized curve of any node,
with its own measured subset and short sum condition.

Return to the hypothesis of Proposition~\ref{pr:local}. Cover the original
box by a grid with side lengths $T_0,T_0,T_0,W_0$. Its total volume is
$O(T^3\max(1,W,J^\kk/T))$. Indeed, if $T_0=T$ then
$W_0=\max(1,W,J^\kk/T)$, and if $T_0<T$ then $J^\kk/T_0=1$.
Fix one of these boxes and restrict $\mathcal U$ to it. Choose a large
fixed dyadic integer $K$. Split each parent parameter interval $I$ into $K$ children
of equal length whenever $J_I\ge K$. If there are four children
separated pairwise by at least one child length whose absolute sums
are each at least $|F_I|/(2K)$, bound $|F_I|^p$ by $(2K)^p$ times
their minimum to the power $p$. Otherwise the children above that
threshold lie in at most nine positions, by choosing a maximal separated
subfamily. The smaller sums have total modulus at most $|F_I|/2$.
H\"older's inequality therefore gives
$$
 |F_I|^p\le 2^p 9^{p-1}\sum_{I'\text{ child of }I}|F_{I'}|^p.
$$
We may use a common constant $C_*$ in this last bound throughout
$11\le p\le12$, independently of $K$.

At a node of length $\sigma$ the image of the fixed box under
$D_I$ lies in a box with sides at most fixed multiples of
$$
 T_0\sigma,\quad T_0\sigma^2,\quad T_0\sigma^3,\quad W_0\sigma^4 .
$$
Use boxes of width $T_I$ in the first three variables.
For the fourth coordinate use width
$$
 W_I'=W_0\sigma^{\kk-r}\ge\max(1,W_0\sigma^4,J_I^\kk/T_I).
$$
The inequalities follow from $W_0\ge J^{\kk-r}$, $0\le\kk-r\le1$
and $\sigma\le1$. If $W_I'>T_I$, subdivide the fourth coordinate at
scale $T_I$ and enlarge the last partial interval to this length.
The resulting width still dominates $J_I^\kk/T_I$ and one because
$T_I=J_I^r\ge J_I^{\kk-r}$. In either case the first three sides in
the volume count are bounded by constant multiples of
$T_0\sigma,T_0\sigma^2,T_0\sigma^r$, respectively.
Since $2\le r\le3$, the total volume in the original coordinates is
at most
\begin{equation}\label{eq:volume}
 C\sigma^{-10}(T_0\sigma)(T_0\sigma^2)(T_0\sigma^r)
              (W_0\sigma^{\kk-r})=C T_0^3 W_0\sigma^{\kk-7}.
\end{equation}
For the four separated children apply the preceding broad assertion
to $F^I$ in each of these boxes. Its ordinary short sums satisfy the
required bound by \eqref{eq:hyp}. The fixed number of choices for the
four children is allowed in the constant. The same bound follows at a
terminal node $1\le J_I<K$ by summing at most $K+1$ short sums.

There are $\sigma^{-1}$ nodes at a given depth. Relative to
$\Lambda^p J^{p/2}T_0^3 W_0$, their total contribution before the
recursive constants is at most
$$
 C_{K,\eps}N^\eps\sigma^{-1+\kk-7+p/2}
 = C_{K,\eps}N^\eps\sigma^{p-11}.
$$
The broad or terminal bound occurs only once on each path. Before
summing over depths the cost of all preceding narrow choices is at
most $C_*^{1+\log_K J}$. Choose $K$ so that
$(C_2'/2)\log_K C_*<\eps/3$ and use exponent $\eps/3$ in the broad
bound. Since $\sigma^{p-11}\le1$, the sum over depths costs
$O(1+\log J)\lesssim_{\eps,C_2'} N^{\eps/3}$ even at $p=11$.
Summing over the initial grid proves \eqref{eq:local}.

\subsection{The case of a long third coordinate}

Let $a\ge2$, $T=N^a$, $W=N^b$, and let $J$ be the largest dyadic
integer at most $N$. Normalize $[1/2,1]$ using $h=\sigma=1/2$ in
\eqref{eq:rescale}. Under \eqref{eq:transform} any box of dimensions
$T,T,T,W$ maps into a bounded number of boxes of those dimensions, and
the determinant is a fixed constant. The new spacing is $2/N$. In a
node of relative length $\sigma'$ a short interval has length at most
$1/(J\sigma')$ in the node coordinates, hence at most $1/J$ before that
change. Thus it contains $O(1)$ samples, and \eqref{eq:hyp} holds
everywhere for $|c_n|\le1$. The size bounds are satisfied, for instance
with $C_2'=4$.

We have $J^2\le T$, $J^\kk/T\le W$, and the two periods are at most
$T$. Repeat each period an integral number of times to reach a length
in $[T,2T]$. The region with the translated last two intervals can now
be covered by a bounded number of the boxes just considered.
Apply \eqref{eq:local} and divide by the number of repeated periods,
which is comparable to $T^2/N^3$. The resulting bound is
$$
 C_\eps N^\eps N^{p/2} T^3 W \frac{N^3}{T^2}
 \lesssim_\eps N^{p+\eps}.
$$
This proves Theorem~\ref{th:main} for $a\ge2$.

\section{Rational arcs and a continuous integral}\label{sec:arcs}

\subsection{Poisson summation}

Assume $a<2$ henceforth. Extend the phases beyond both endpoints by
their fourth degree Taylor polynomials. On the extension the first
through fourth derivatives differ from their endpoint values by
$O_C(\delta)$ within distance $\delta\le1$. Thus $|\phi'''|$ and the
diagonal determinant remain bounded below for a fixed small $\delta$.
Let $w$ be a fixed smooth cutoff supported in the interior of the extended
interval and equal to one on $[1/2,1]$. It suffices to prove
\eqref{eq:goal} for the sum with weights $w(n/N)$ over all integers.
Indeed, convolution in the first coordinate with the Dirichlet kernel
of the desired integer interval recovers $S_I$. The normalized
$L^1$ norm of that kernel over a period is $O(\log(2N))$, by the
geometric sum formula.

Set $Q=\lfloor N^{1-a/2}\rfloor$. By Dirichlet approximation and
periodicity, cover the second variable by arcs
$$
 X_2=N^2 c/q+B,\quad 1\le q\le Q,\quad
 0\le c<q,\quad (c,q)=1,\quad |B|\le R_q=N^2/(qQ).
$$
For each arc let $\lambda=N/q$. We have $N^a\le R_q\le\lambda^2$
and $R_q\le 2\lambda N^{a/2}$. Set
$$
 A=X_1,\quad u=X_3,\quad v=X_4,\quad
 P(t)=Bt^2+u\phi(t)+v\psi(t).
$$
For a compactly supported $C^2$ cutoff $\eta$ in the enlarged interval,
define
$$
 S_\eta=\sum_{n\in\Z}\eta(n/N)e(cn^2/q+An/N+P(n/N)).
$$
In each residue class the periodization is $C^2$, so its Fourier series
converges absolutely. Applying Poisson summation gives
\begin{equation}\label{eq:poisson}
 S_\eta=\lambda\sum_{m\in\Z}G_q(c,m)
 \int\eta(t)e((A-m\lambda)t+P(t))\,dt,\quad
 G_q(c,m)=\sum_{r\bmod q}e((cr^2+mr)/q).
\end{equation}
The bound $|G_q(c,m)|\le\sqrt{2q}$ follows by squaring, since only
differences $l$ with $2cl\equiv0\bmod q$ survive.

We record the integration by parts estimate of \cite[Lemma~2.2]{FFGH}
in the form used here. Suppose $\eta$ is supported on an interval
$D$ of length $O(\Delta)$ with
\begin{equation}\label{eq:farhyp}
 \Delta^j\|\eta^{(j)}\|_\infty\lesssim1\ (0\le j\le2),\quad
 \Delta |P''|+\Delta^2 |P'''|\lesssim\lambda\ \text{on }D .
\end{equation}
The terms of \eqref{eq:poisson} with
$\dist(m\lambda-A,P'(D))\ge\lambda$ have total modulus bounded by
$C\sqrt q/(\lambda\Delta)$. Indeed, rescale $D$ to bounded length.
At distance in $[j\lambda,(j+1)\lambda)$, $j\ge1$, the rescaled phase
has first derivative of modulus at least $j\lambda\Delta$ and second and
third derivatives $O(\lambda\Delta)$. Two integrations by parts, with
no boundary terms, give an integral of size
$$
 O\left(\Delta\left(
 (j\lambda\Delta)^{-2}
 +\frac{\lambda\Delta}{(j\lambda\Delta)^3}
 +\frac{(\lambda\Delta)^2}{(j\lambda\Delta)^4}\right)\right)
 =O\left(\frac{\Delta}{(j\lambda\Delta)^2}\right).
$$
Each distance range contains $O(1)$ indices because $P'(D)$ is an
interval. Sum $j^{-2}$ and multiply by $O(\lambda\sqrt q)$.
There are only $O(1)$ indices at distance less than $\lambda$, since
$P'(D)$ has length $O(\lambda)$.

\subsection{A maximal integral at exponent eleven}

Define
$$
 \mathcal I(A,B,u,v)=
 \sup_D\left|\int_D e(At+P(t))\,dt\right|,
$$
where $D$ ranges over subintervals of the enlarged parameter interval.
The supremum is measurable by restriction to a countable dense family.

\begin{lemma}\label{le:cont}
For fixed $C'>0$ and $11\le p\le12$,
$$
 \int_{\substack{|B|,|u|,|v|\le C'N^2\\ A\in\R}}
       \mathcal I(A,B,u,v)^p\,dA\,dB\,du\,dv\lesssim_{C'}\log(2N).
$$
\end{lemma}

\begin{proof}
Write $g(t)=At+P(t)$. For $Z\ge1$, if
$\mathcal I>C_3/Z$ with $C_3$ sufficiently large, then at some
point $t$ we have
\begin{equation}\label{eq:jet}
 |g^{(j)}(t)|\lesssim Z^j,\quad 1\le j\le4 .
\end{equation}
To prove this, note that $P'''=\phi'''(u+v\rho)$ has at most one
zero unless $u=v=0$. Thus $P''$ has at most two intervals of
monotonicity, and $g'$ at most three. The case of a polynomial of
degree at most two is included by taking constant derivative intervals
as single pieces.

In any interval of integration, first remove the parts where $|g'|>Z$,
splitting them where necessary into intervals of monotonicity of $g'$.
Next remove the parts where $|g''|>Z^2$ and finally those where
$|u+v\rho|>Z^3$. Each cut produces only a bounded number of intervals,
using respectively the monotonicity counts for $g',g''$ and the
monotonicity of $\rho$. The van der Corput tests of orders one, two and
three bound the total integral on these pieces by $O(Z^{-1})$, since
$|\phi'''|\gtrsim1$ in the last test. On the remainder we have the first
three inequalities in \eqref{eq:jet}. If $|g^{(4)}|>Z^4$ everywhere on
it, the fourth derivative test on each remaining interval again gives
$O(Z^{-1})$. This proves \eqref{eq:jet} without any monotonicity
assumption on the fourth derivative.

Invertibility of the derivative frame gives
$|(A,B,u,v)|\lesssim Z^4$, so $|g^{(4)}|\lesssim Z^4$ throughout
the parameter interval. Taylor's formula moves \eqref{eq:jet} to
a grid of spacing $1/Z$ with a fixed enlargement of the constants.
At each grid point the four linear inequalities define a set of volume
$O(Z^{10})$ by the same determinant bound. Consequently the level set
has volume $O(Z^{11})$.

On $|A|\le C'' N^2$, sum over dyadic $1\le Z\le N^2$ the levels
$C_3/Z<\mathcal I\le 2C_3/Z$, taking $C_3$ larger than the parameter
interval length. Their total contribution is
$O(\sum_Z Z^{11-p})=O(\log(2N))$. The smaller amplitudes contribute
$O(N^{8-2p})$ by the box volume. For $|A|>C''N^2$ with $C''$ large
enough, $|g'|\ge |A|/2$. The first derivative test on its monotonicity
intervals gives $\mathcal I\lesssim |A|^{-1}$. This tail costs at most
$O(N^6\int_{C''N^2}^\infty A^{-p}\,dA)=O(N^{8-2p})$.
\end{proof}

\section{Partition according to curvature}\label{sec:tree}

\subsection{A stopping rule}

Fix $q,c$ and $(B,u,v)$ on the arc. The function $P''$ may vanish
where $P'''$ vanishes. A partition using just the size of $P''$ would
then give little information on the length over which it is stable.
Write $F=P''$ in this section and choose a dyadic number $D$ with
$$
 D\le1+|B|+|u|+|v|<2D,\quad D\lesssim R_q\le\lambda^2.
$$
We have $|F|+|F'|+|F''|\lesssim D$.
When $D$ is large the reverse bound holds as well. The determinant of
the map from $(B,u,v)$ to $(F,F',F'')$ is $2(\phi''')^2\rho'$.

Use the cubic spline $b_4=\one_{[0,1]}^{*4}$. Its integer translates
sum to one, and it satisfies
$$
 b_4(t)=2^{-3}\sum_{l=0}^4\binom4l b_4(2t-l).
$$
Both facts follow by convolution from the tiling by unit intervals
and subdivision into halves. Start with translates of this spline
at a fixed small dyadic step $\tau_0$, multiplied by $w$.
The step is small enough that a fixed enlargement of each initial
spline meeting the support of $w$ lies inside the extended interval.
At step $\tau$ a spline centered at $t_0$ has support of length
$4\tau$. Retain or subdivide it by the rule below, merging children
with the same center at each step. A child whose left endpoint has
index $j$ in the finer grid can only come from indices $i$ with
$j=2i+l$, $0\le l\le4$. Since
$$
 \sum_{l\text{ even}}\binom4l=\sum_{l\text{ odd}}\binom4l=8,
$$
the merged coefficients belong to $[0,1]$ by induction. Splines disjoint
from the support of $w$ can be discarded at any stage.

Set $S=|F(t_0)|$, $V=|F'(t_0)|+D\tau$. Take a sufficiently large fixed
$C_4$.
\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\item If $\tau(S+V\tau)\le\lambda$, retain the spline as a core piece.
\item Otherwise, if $S\ge C_4 V\tau$, retain it as a regular piece.
\item In all other cases subdivide it.
\end{enumerate}
This procedure is independent of $A$. Each retained summand is a scalar
of modulus at most one times a fixed cutoff
$\eta(t)=w(t)b_4((t-t_0)/\tau+2)$ with
$\|\eta^{(j)}\|_\infty\lesssim\tau^{-j}$ for $j\le2$.
Only the scalar and the decision to retain it depend on the three
parameters.

\begin{lemma}\label{le:sites}
Every retained step satisfies $\tau\gtrsim1/\lambda$. For each fixed
$(B,u,v)$ the total number of retained pieces is $O(\log^2(2N))$.
On a fixed enlargement of each regular support,
\begin{equation}\label{eq:regular}
 |P''|\sim S,\quad |P'''|\lesssim S/\tau,\quad
 D\tau^2\lesssim S\lesssim D\tau,\quad S\tau\gtrsim\lambda .
\end{equation}
\end{lemma}

\begin{proof}
Write $S_p,V_p$ for the quantities at a parent of step $2\tau$.
For each of its children $|t_0-t_p|\le2\tau$, so $V\sim V_p$
by $|F''|\lesssim D$ and the term $D\tau$ in $V$. Since the parent
failed both tests,
$$
 \lambda<2\tau(S_p+2\tau V_p)\lesssim D\tau,\quad
 S\le S_p+O(\tau V_p)\lesssim \tau V.
$$
As $D\lesssim\lambda^2$, this gives $\tau\gtrsim\lambda^{-1}$. Thus
at every visited center we have
\begin{equation}\label{eq:site}
 S\lesssim\tau V.
\end{equation}
At the initial step both bounds hold with constants depending on
$\tau_0$, because $\lambda\ge1$ and $V\ge D\tau_0$. The core test must
succeed once $D\tau$ is a sufficiently small multiple of $\lambda$.
This gives $O(\log(2N))$ levels, and the refinement identity shows that
the retained pieces, with their coefficients, sum exactly to $w$.
For $|t-t_0|\le 4\tau$, Taylor's formula gives
$|F(t)-F(t_0)|\lesssim \tau V$ and $|F'(t)|\lesssim V$.
On a regular piece $S\ge C_4\tau V$, so for large fixed $C_4$ this
gives $|F(t)|\sim S$ and $|F'(t)|\lesssim S/\tau$.
Moreover $D\tau^2\lesssim S\lesssim D\tau$ by the test and
\eqref{eq:site}. Since $\lambda<\tau(S+\tau V)$, we get $S\tau\gtrsim\lambda$.

We count centers at each level. A bounded $D$ forces $\tau$ to be
bounded below by the child estimate $\lambda\lesssim D\tau$ and
$\lambda\ge1$, with the initial step fixed. For $\tau$ bounded below
there are only $O(1)$ centers on the bounded parameter interval. We may
therefore assume $D$ is large and $\tau$ sufficiently small.
For a sufficiently large fixed $C_5$, group the centers satisfying
$|F'(t_0)|\ge C_5D\tau$ by the dyadic size $V_1$ of $|F'(t_0)|$.
There are $O(\log(2N))$ ranges. On an interval of
length $c\tau$ about each center in one range we have
$|F'|\sim V_1$ and $|F|\lesssim\tau V_1$, by \eqref{eq:site}.
Choose $c$ small enough for these intervals to be disjoint. On their
union $E$, change variables on each of the at most two monotonicity
intervals of $F$ to get
$$
 V_1 |E|\lesssim\int_E|F'(t)|\,dt\lesssim\tau V_1 .
$$
There are therefore only $O(1)$ centers per range.

In the other case $|F'|\lesssim D\tau$ and $|F|\lesssim D\tau^2$
at the centers. Thus $|u|+|v|\gtrsim D$ from
$F=2B+u\phi''+v\psi''$. Since $|u+v\rho|\lesssim D\tau$ there,
we have $|v|\gtrsim D$ for sufficiently small $\tau$.
The lower bound for $|\rho'|$ places all these centers in an interval
of length $O(\tau)$. This completes the count.
\end{proof}

\subsection{The core pieces}

On a core piece \eqref{eq:farhyp} holds with $\Delta=\tau$ by
Taylor's formula. The far terms cost $O(\sqrt N)$ for each piece,
since $\lambda\tau\gtrsim1$ and $q\le N$. Every remaining integral in
\eqref{eq:poisson} is bounded by $C\mathcal I(A-m\lambda,B,u,v)$.
Indeed, the primitive of the exponential starting at the left endpoint
is bounded by $\mathcal I$, and $\|\eta'\|_1=O(1)$. There are $O(1)$
such terms per piece. By Lemma~\ref{le:sites} and H\"older's inequality,
up to powers of $\log(2N)$, the $p$th power of the total core contribution is bounded by
$$
 N^{p/2}+N^p q^{-p/2}\sum_{m\in\Z}
                     \mathcal I(A-m\lambda,B,u,v)^p.
$$
The sum was enlarged only after bounding the pointwise number of terms.

For the first term sum the box volumes using
$\sum_{q\le Q}qR_q=N^2$. For the second term Tonelli's theorem gives
$$
 \int_0^N\sum_{m\in\Z}\mathcal I(A-m\lambda,B,u,v)^p\,dA
 =q\int_\R\mathcal I(A,B,u,v)^p\,dA,
$$
because $N=q\lambda$. There are at most $q$ reduced numerators for each
denominator. Lemma~\ref{le:cont} therefore bounds the total over the arcs by
$$
 C_\eps N^\eps\left(N^{p/2+3+a+b}
                 +N^p\sum_{q\le Q}q^{2-p/2}\right)
 \lesssim_\eps N^{p+\eps}.
$$

\section{Regular pieces and completion of the proof}\label{sec:apply}

\subsection{A short sum bound}

On each regular piece replace $S$ by a dyadic number within a factor
two of it. Define
\begin{equation}\label{eq:regularpar}
 L=S\tau^2,\quad J_0=S\tau/\lambda,\quad
 \Delta=\lambda/S,\quad M=N/\sqrt{qS}.
\end{equation}
The regularity bounds give $J_0\gtrsim1$, $S\lesssim D\lesssim\lambda^2$
and $\Delta\lesssim\tau$. We also have
$$
 J_0^2/L=S/\lambda^2\lesssim1,\quad
 M^2J_0=N\tau,\quad J_0\Delta=\tau .
$$

The following estimate is adapted from \cite[Lemma~3.2]{FFGH}. Let
$H$ be an interval of length $O(\Delta)$ and $H^+$ its enlargement
by $\delta\Delta$ on each side for a fixed $\delta>0$. Suppose that
$\widetilde P$ is a real $C^3$ phase on $H^+$ with
$$
 |\widetilde P''|\sim S,\quad
 |\widetilde P'''|\lesssim S/\Delta .
$$
Then for every $A'$ the sum
\begin{equation}\label{eq:short}
 \sum_{n/N\in H}
 \eta(n/N)e(cn^2/q+A'n/N+\widetilde P(n/N))
\end{equation}
is $O_\delta(M\log(2N))$ in modulus. Since $\eta$ vanishes off
the spline support, $H$ can be intersected with that support before
adding the margins.

Indeed, insert a smooth cutoff equal to one on the subinterval and
supported on the enlarged interval, with derivatives of order $j$
bounded by $C_j\Delta^{-j}$. The product with $\eta$ obeys the
same derivative bounds since $\Delta\lesssim\tau$. The far terms
in \eqref{eq:poisson} cost
$$
 O(\sqrt q/(\lambda\Delta))=O(\sqrt q S/\lambda^2)=O(M),
$$
since $S^{3/2}\lesssim\lambda^3$. The remaining $O(1)$ integrals
are $O(S^{-1/2})$ each by the second derivative test with bounded
variation amplitude. Multiplication by $\lambda\sqrt{2q}$ gives $O(M)$.
This estimates the smoothed sum uniformly in $A'$. Projection in $A'$
onto the consecutive indices in $NH$ has convolution norm
$O(\log(2N))$ on the period of length $N$. The inserted cutoff equals one
on $H$, giving precisely \eqref{eq:short}.

\subsection{Rescaling and the short sum hypothesis}

Fix the step $\tau$, center $t_0$, dyadic sizes $D,S$, and $q,c$.
Let $\mathcal V$ be the set of triples $(B,u,v)$ for which the piece
is retained as regular with these sizes. All tests in the finite
refinement are Borel measurable and independent of $A$. We may assume
$\mathcal V$ nonempty and omit the scalar coefficient of modulus at most
one in an upper bound for the individual moment. Apply
\eqref{eq:rescale} with $t=t_0+\tau y$.
Initially $-2\le y\le2$. The dual change of variables gives
\begin{equation}\label{eq:regmap}
 X_1=\tau(A+P'(t_0)),\quad X_2=\tau^2P''(t_0)/2,\quad
 X_3=\tau^3(u+\rho(t_0)v),\quad X_4=\tau^4 v .
\end{equation}
The determinant is $\tau^{10}$. In the new variables the sum, apart
from a factor of modulus one, is
$$
 \sum_{n}\eta(n/N)e(cn^2/q)
             e(X\cdot\gam_{I_0}(y_n)),\quad y_n=(n/N-t_0)/\tau .
$$
We use $I_0$ to label the normalization centered at $t_0$ and of scale
$\tau$. The last three coordinates of the image of $\mathcal V$ lie
in intervals of lengths
\begin{equation}\label{eq:regshape}
 O(L),\quad O(L),\quad O(W),\quad
 W=\tau^4\min(N^b,D)\lesssim L .
\end{equation}
Indeed $|u+\rho(t_0)v|\lesssim S/\tau$ and $D\tau^2\lesssim S$
by \eqref{eq:regular}, and $|v|\lesssim\min(N^b,D)$.

Choose a dyadic integer $J\sim J_0$ with $J\ge1$. We shall apply
Proposition~\ref{pr:local} with $T=C_6L$ and
$\Lambda=C_7 M\log(2N)$. Choose $C_6$ large enough that
$T\ge\max(1,J^2,W)$ and that the $O(L)$ widths above fit inside $T$.
For the parameter range $[-2,2]$, split the sum into four unit intervals.
On $d\le y\le d+1$ write $z=y-d$ and use the phases
$\phi_{I_0}(z+d),\psi_{I_0}(z+d)$ in the last two coordinates.
The first coordinate becomes $X_1+2dX_2$, the others are unchanged,
and the constant phase can be dropped. This shear has determinant one.
If $X_1$ ranges over any interval of length $L$, its new range has
length $O(L)$. We can increase $C_6$ to account for this, and cover
the fourth coordinate by a bounded number of intervals of length $W$.

To check \eqref{eq:hyp}, fix an actual point of the image with arbitrary
first coordinate. At a node of length $\sigma$ in the unit parameter
interval the new variable is $z'=(z-h)/\sigma$. Its short intervals
have length at most $1/(J\sigma)$ and hence correspond to intervals of
length $O(\tau/J)=O(\Delta)$ in $t$.
The quadratic rational phase is part of the coefficients and remains
unchanged. A variation of size $c_0 T_I$ in the new physical coordinates
adds to the real phase a linear combination of the normalized
coordinates with coefficients $O(c_0T_I)$. Since $r\ge2$,
$$
 T_I\le C_6 L\sigma^2 .
$$
The normalized curve has bounded derivatives of orders one through four
on the node and a fixed small enlargement of it. Indeed, the normalization
in \eqref{eq:rescale} applies on the enlarged interval by
$|t-t_0|\le4\tau$ and the choice of $\tau_0$. No higher derivatives are
required.

Returning to $t$, the changes in the second and third derivatives
are bounded by
$$
 C c_0 T_I/(\tau\sigma)^2\lesssim c_0 S,\quad
 C c_0 T_I/(\tau\sigma)^3\lesssim c_0 S/(\tau\sigma).
$$
Since $\sigma\ge1/J$ and $\Delta=\tau/J_0\lesssim\tau\sigma$, we can
fix $\delta>0$ small enough that a margin of length $\delta\Delta$ on
either side of every short interval stays within the enlarged node and
within $|t-t_0|\le4\tau$. First fix $C_6$, then take $c_0$ small enough
that the perturbation of $P''$ is less than half its lower bound there.
The new phase satisfies
$|\widetilde P''|\sim S$ and $|\widetilde P'''|\lesssim S/\Delta$
on the interval with margins. Thus \eqref{eq:short} gives \eqref{eq:hyp}
at all nodes for a common $C_7$. In particular, the perturbed point need
not belong to the initial rational arc.
The sum of the coefficient moduli is $O(N)$, $T\lesssim N^2$, and
$M=\lambda\sqrt q/\sqrt S\gtrsim1$, so a fixed polynomial size bound
as in Proposition~\ref{pr:local} suffices.

\subsection{Period averaging and summation}

The modulus in the new variables is periodic in $X_1$ with period
$N\tau$, since $N\tau y_n=n-Nt_0$. The range obtained from
$0\le A\le N$ in \eqref{eq:regmap} can be replaced by $[0,N\tau]$
for each fixed triple of the last variables. First integrate over the image of
$\mathcal V$ in those variables. If $g(X_1)$ denotes the resulting
nonnegative periodic function for the $p$th power, then
$$
 \int_0^{N\tau}g(x)\,dx
 \le\frac{N\tau}{L}\sup_s\int_s^{s+L}g(x)\,dx .
$$
Indeed, Tonelli's theorem and periodicity yield
$$
 \int_0^{N\tau}\int_s^{s+L}g(x)\,dx\,ds
 = L\int_0^{N\tau}g(s)\,ds .
$$
The starting point in the supremum is common to all triples, even when
$L>N\tau$. Apply Proposition~\ref{pr:local} on this interval times the
image of $\mathcal V$, using \eqref{eq:regshape} and the four unit parameter
intervals above. Their short sum bounds hold for every first coordinate.

There are $O(1/\tau)$ possible centers for a fixed step.
Lemma~\ref{le:sites} bounds the pointwise number of active pieces by
a power of $\log(2N)$, so we may sum their $p$th moments with a
logarithmic loss. Including the Jacobian and all centers gives, at
fixed dyadic parameters and fixed arc, an upper bound of
\begin{align*}
 &C_\eps N^\eps\tau^{-1}\frac{N\tau}{L}\tau^{-10}
 M^p J_0^{p/2}L^3\max(1,W,J_0^\kk/L)\\
 &\hspace{12mm}\lesssim_\eps
 N^{1+p/2+\eps} D^2\tau^{p/2-4} N^b .
\end{align*}
Indeed $M^2 J_0=N\tau$ and $L^2=S^2\tau^4\lesssim D^2\tau^6$.
Also $\max(1,W)\le N^b$ and
$$
 J_0^\kk/L=S^{\kk-1}\tau^{\kk-2}\lambda^{-\kk}
 \lesssim R_q^{\kk-1}\lambda^{-\kk}
 \lesssim N^{a(\kk-2)/2}\le N^b.
$$
For the last bounds use $R_q\le2\lambda N^{a/2}$,
$\lambda\ge N^{a/2}$ and $b-a(\kk-2)/2=\kk(1-a/2)\ge0$.

The power of $\tau$ is positive and the numbers of dyadic choices of
$S,D$ are logarithmic. Finally
$$
 \sum_{q\le Q}qR_q^2
 =\frac{N^4}{Q^2}\sum_{q\le Q}\frac1q
 \lesssim N^{2+a}\log(2N).
$$
As $1+p/2+b+2+a=p$, reducing the auxiliary losses gives
\eqref{eq:goal}. This completes the proof of Theorem~\ref{th:main}.

\medskip
\Needspace{8\baselineskip}
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}